\documentclass[11pt]{amsart}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{amsmath}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=red,
citecolor=cyan,
pdftitle={On a Problem of Valiron Concerning Common Borel Directions}
}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}{Lemma}[section]

\theoremstyle{definition}
\newtheorem{defin}{Definition}
\newtheorem{rem}{Remark}[section]
\newtheorem*{Que}{Question}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sph}{\widehat{\C}}

\title[Common Borel directions]{On a Problem of Valiron Concerning Common Borel Directions}
\date{}
 \author{Mingjin Li}
     \address{Mingjin Li\newline School of Mathematical Sciences, Guizhou Normal University, Guiyang, 550025, P.R. China. }
     \email{limingjin2022@163.com}

      \author{Xuxu Xiang}
     \address{Xuxu Xiang\newline School of Mathematical Sciences, Guizhou Normal University, Guiyang, 550025, P.R. China. }
     \email{xiangxuxu@gznu.edu.cn}


\begin{document}
\begin{abstract}
Let \(f\) be a meromorphic function of finite positive order.
Valiron asked whether \(f\) and its derivative \(f'\) have a common
Borel direction. In this paper, we first give a negative answer to
this question by constructing a meromorphic function \(f\) of finite
positive order for which the Borel directions of \(f\) and \(f'\)
lie in two disjoint closed angular intervals. We then establish a
necessary and sufficient condition for a meromorphic function of
finite positive order and its derivative to have a common Borel
direction. The condition is expressed in terms of the spherical
derivatives of \(f\) and \(f'\). As a consequence, we obtain a
criterion involving the angular distribution of the \(a\)-points
of \(f\) and \(f'\) for almost every fixed \(a\).
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec1}

For a meromorphic function \(f\) on \(\C\), let \(T(r,f)\) denote the
Nevanlinna characteristic function of \(f\). The order of growth
of \(f\) is defined by
\[
 \rho(f)=\limsup_{r\to\infty}\frac{\log T(r,f)}{\log r}.
\]
For the standard notation and fundamental results of Nevanlinna
theory, we refer the reader to \cite{H1964}.

Let \(\T=\mathbb R/(2\pi\mathbb Z)\). For \(I\subset\T\), set
\[
 \Omega(I)=\{z\in\C\setminus\{0\}:\arg z\in I\}.
\]
For \(a\in\sph\), let \(n(r,I,a,f)\) denote the number of
\(a\)-points of \(f\) in \(\Omega(I)\cap\{z:|z|\leq r\}\), each
point being counted according to its multiplicity. If \(a=\infty\),
we count the poles of \(f\).

\begin{defin}[{\cite[Definition~1.1]{Q2024}}]
Let \(f\) be a meromorphic function of order
\(\rho\in(0,\infty)\). The ray \(\arg z=\theta\) is called a
\emph{Borel direction} of \(f\) if, for any given
\(\varepsilon\in(0,\pi)\),
\begin{equation}\label{eq1.1}
 \limsup_{r\to\infty}
 \frac{\log^+ n(r,(\theta-\varepsilon,\theta+\varepsilon),a,f)}
      {\log r}=\rho
\end{equation}
holds for all \(a\in\sph\) with at most two exceptions.
Here we take \(\log^+0=0\).
\end{defin}

Denote by \(\cB(f)\) the set of all \(\theta\in\T\) such that
\(\arg z=\theta\) is a Borel direction of \(f\). Valiron
\cite{V1929} proved that \(\cB(f)\ne\emptyset\) for a meromorphic
function \(f\) of finite positive order. It is well known that
\(\rho(f')=\rho(f)\). In connection with the above result, the
following question of Valiron was stated in \cite[Question~1]{Q2024}.

\begin{Que}
Let \(f\) be a meromorphic function of finite positive order.
Do \(f\) and its derivative \(f'\) have a common Borel direction?
\end{Que}

For entire functions, Milloux \cite{M1951} proved that every Borel
direction of \(f'\) is also a Borel direction of \(f\). Thus the
above question has an affirmative answer for entire functions.
For meromorphic functions, Zhang and Dai \cite{Z1989} verified that
the positive real axis is a Borel direction of \(g'\) and is not a
Borel direction of \(g\), where
\[
                  g(z)=\frac{e^z}{1+e^{iz}}.
\]
This example shows that the inclusion \(\cB(g')\subseteq\cB(g)\)
may fail. However, \(g\) and \(g'\) still have a common Borel
direction. In fact, let \(a\in\C\setminus\{0\}\) and put
\(z_n=\log a+2n\pi i\), where a determination of \(\log a\) is
fixed. Uniformly on \(|z-z_n|=1\), we have
\[
       g(z)=e^z+o(1),\qquad g'(z)=e^z+o(1),\qquad n\to\infty.
\]
The discs \(|z-z_n|<1\) are pairwise disjoint and lie in the
upper half-plane for all large \(n\), where \(g\) and \(g'\) are
holomorphic. Since \(\min_{|z-z_n|=1}|e^z-a|>0\) is independent of
\(n\), Rouch\'e's theorem gives an \(a\)-point of each function
in each of these discs for all large \(n\). In any angular domain
about the positive imaginary axis, both counting functions are
therefore bounded below by \(cr\) for all large \(r\), where
\(c>0\). As \(\rho(g)=\rho(g')=1\), we obtain
\(\pi/2\in\cB(g)\cap\cB(g')\).

We first give a negative answer to Valiron's question by establishing
the following result. Here and in what follows, \(I_1\Subset I_2\)
means that \(\overline{I_1}\) is contained in the open interval \(I_2\).

\begin{thm}\label{th1.1}
There exist a transcendental meromorphic function \(f\) of finite
positive order and two nonempty open intervals
\(I_1\Subset I_2\subsetneq\T\) such that
\begin{equation}\label{eq1.2}
 \lim_{\substack{|z|\to\infty\\ z\in\Omega(I_2)}} |f(z)|=\infty
\end{equation}
and, for each \(a\in\C\),
\begin{equation}\label{eq1.3}
 n(r,\T\setminus I_1,a,f')=O(\log r),\qquad r\to\infty.
\end{equation}
The constant in \eqref{eq1.3} may depend on \(a\).
\end{thm}

\begin{cor}\label{cor1.2}
There exists a meromorphic function \(f\) of finite positive order
such that \(\cB(f)\cap\cB(f')=\emptyset\).
\end{cor}

\begin{proof}
By \eqref{eq1.2}, \(n(r,I_2,a,f)=O(1)\) for every \(a\in\C\).
Hence \(\cB(f)\subseteq\T\setminus I_2\). On the other hand, if
\(\theta\notin\overline{I_1}\), then a sufficiently small interval
about \(\theta\) is contained in \(\T\setminus I_1\). It follows
from \eqref{eq1.3} and \(\rho(f')>0\) that
\(\cB(f')\subseteq\overline{I_1}\). This proves the assertion.
\end{proof}

In view of Corollary~\ref{cor1.2}, it is natural to ask under
what conditions a meromorphic function \(f\) of finite positive
order and its derivative \(f'\) have a common Borel direction.
To state our second result, let
\[
                  g^\#(z)=\frac{|g'(z)|}{1+|g(z)|^2}
\]
denote the spherical derivative of a meromorphic function \(g\),
where we take \(g^\#=(1/g)^\#\) at a pole. For an open interval
\(I\subset\T\) and \(s>0\), put
\begin{equation}\label{eq1.4}
 \mathcal D_s(I,g)=\frac1\pi\int_{\substack{|z|>1\\ \arg z\in I}}
                 \frac{(g^\#(z))^2}{|z|^s}\,dA(z),
\end{equation}
where \(dA\) denotes plane area. Let \(\mathcal W\) be the family of
all smooth \(2\pi\)-periodic functions \(\omega\) with
\(0\leq\omega\leq1\). For \(\omega\in\mathcal W\), set
\begin{equation}\label{eq1.5}
 \begin{aligned}
 W_\omega(z,f)&=\omega(\arg z)(f^\#(z))^2
       +(1-\omega(\arg z))((f')^\#(z))^2,\\
 S_\omega(r,f)&=\frac1\pi\int_{1<|z|\leq r}W_\omega(z,f)\,dA(z).
 \end{aligned}
\end{equation}

\begin{thm}\label{th1.3}
Let \(f\) be a meromorphic function of order
\(\rho\in(0,\infty)\). Then the following statements are equivalent.
\begin{itemize}
\item[{\rm (i)}] \(f\) and \(f'\) have a common Borel direction.
\item[{\rm (ii)}] For any \(0<s<\rho\) and any \(\varepsilon>0\),
there exists an open interval \(I\subset\T\) of length less than
\(\varepsilon\) such that
\begin{equation}\label{eq1.6}
                     \mathcal D_s(I,f)=\mathcal D_s(I,f')=\infty .
\end{equation}
\item[{\rm (iii)}] For every \(\omega\in\mathcal W\),
\begin{equation}\label{eq1.7}
       \limsup_{r\to\infty}\frac{\log^+ S_\omega(r,f)}{\log r}=\rho.
\end{equation}
\item[{\rm (iv)}] For every \(\omega\in\mathcal W\) and every
\(0<s<\rho\),
\begin{equation}\label{eq1.8}
         \int_{|z|>1}\frac{W_\omega(z,f)}{|z|^s}\,dA(z)=\infty.
\end{equation}
\end{itemize}
\end{thm}

In Theorem~\ref{th1.3} (ii), the same angular interval is used for
\(f\) and \(f'\). There is no requirement that the large
contributions to the two integrals come from the same annuli.
In (iii) and (iv), the weight depends only on
the argument of \(z\). For the function in Theorem~\ref{th1.1}, we
shall see that one can choose \(\omega\) such that
\(S_\omega(r,f)=O(\log r)\).

We briefly explain the idea of the proof of Theorem~\ref{th1.1}.
Suppose that \(F\) is
meromorphic in a neighbourhood of the closure of a bounded domain
\(G\) with finitely many smooth boundary components. If
\(|F'(z)|>|a|\) on \(\partial G\), then \(F'-a\) and \(F'\) have
the same number of zeros in \(G\), since they have the same poles
with the same multiplicities. Thus it suffices to control the zeros
of \(F'\) and the modulus of \(F'\) on certain curves. A pole of
\(F\) of high multiplicity is particularly useful here. It
contributes to the order of growth of \(F\) and gives no zero of
\(F'\).

We first construct a mapping in an annulus. One point at which the
mapping takes a finite value has large local degree. We enclose this
point in a small disc and require the mapping to be bounded away
from zero in a larger angular domain. The distinction between these
two sets is needed when we apply a quasiconformal mapping to the
plane. The construction in the annulus is given in
Sections~\ref{sec2}--\ref{sec6}. In Section~\ref{sec7}, we prove
Theorem~\ref{th1.1}. Finally, in Section~\ref{sec8}, we prove
Theorem~\ref{th1.3} and give a criterion in terms of \(a\)-points.
The proof of Theorem~\ref{th1.3} is independent of the construction
in Sections~\ref{sec2}--\ref{sec7}.

\section{A Lemma on Annuli}\label{sec2}

Let \(g\) be a sense-preserving quasimeromorphic mapping and let
\(i(z,g)\) be its local degree at \(z\). If \(g\) is meromorphic
near \(z\) and \(g(z)\ne\infty\), then \(i(z,g)-1\) is the
multiplicity of \(z\) as a zero of \(g'\), with the usual convention
at an ordinary point. Put
\[
 B(g,E)=\sum_{\substack{z\in E\\ g(z)\ne\infty}}(i(z,g)-1).
\]
This sum is unchanged by an orientation-preserving change of the
independent variable, provided the set \(E\) is changed accordingly.
We denote the complex dilatation of \(g\) by \(\mu_g\). At a pole we
use \(1/g\) as a local coordinate in the range.

\begin{lem}\label{le2.1}
Put \(\cK=\{z:1/2\leq |z|\leq2\}\). There exist a number
\(0<\gamma<1/10\), a positive integer \(d\), two open intervals
\(J_1\Subset J_2\subsetneq\T\) and a closed disc \(D_s\) such that
\[
 D_s\subset\{z:1/2<|z|<2\}\cap\Omega(J_1)
\]
and the following assertions hold.

For each \(0<k<1\), there exist \(0<r_-<1/2\), \(r_+>2\) and
positive constants \(c,C,N_0\) such that, for any \(N\in d\mathbb N\)
with \(N\geq N_0\), setting
\begin{equation}\label{eq2.1}
 N^+=d\left\lfloor (1+\gamma)N/d+1/2\right\rfloor ,
\end{equation}
we can find a quasimeromorphic mapping \(G_N:\sph\to\sph\) with
\(\|\mu_{G_N}\|_\infty\leq k\) satisfying the following conditions.
\begin{itemize}
\item[{\rm (i)}] In neighbourhoods of \(\{|z|\leq r_-\}\) and
\(\{|z|\geq r_+\}\), respectively,
\begin{equation}\label{eq2.2}
 G_N(z)=b_N^-z^N,\qquad G_N(z)=b_N^+z^{N^+},
 \qquad \big|\log|b_N^\pm|\big|\leq CN.
\end{equation}
\item[{\rm (ii)}] Let \(\cA=\{z:r_-\leq|z|\leq r_+\}\). Then
\begin{equation}\label{eq2.3}
 |G_N(z)|\geq e^{-CN},\qquad
 z\in\cA\cap\big(\Omega(J_2)\cup(\C\setminus\cK)\big).
\end{equation}
\item[{\rm (iii)}] We have
\begin{equation}\label{eq2.4}
 B(G_N,\cA\setminus D_s)\leq C,\qquad B(G_N,D_s)\leq CN.
\end{equation}
Moreover, \(G_N\) is holomorphic in a fixed neighbourhood of
\(\partial D_s\), and
\begin{equation}\label{eq2.5}
               |G_N'(z)|\geq e^{-CN},\qquad z\in\partial D_s.
\end{equation}
\item[{\rm (iv)}] The mapping \(G_N\) has a pole of multiplicity
at least \(cN\) in \(\cK\), and \(\deg G_N\leq CN\).
\end{itemize}
\end{lem}

The intervals \(J_1,J_2\) and the disc \(D_s\) in Lemma~\ref{le2.1}
are independent of \(k\). This fact enables us to choose \(k\)
after the angular intervals have been fixed.

We shall frequently use the following elementary observation.
Let \(p\) be holomorphic on a neighbourhood of a compact set \(E\)
and \(\inf_E|p'|>0\). If, in a conformal coordinate in the range,
a mapping is of the form
\begin{equation}\label{eq2.6}
 H(z)=e^{Np(z)}A_N(z),\quad
 c\leq |A_N(z)|\leq C,\quad |DA_N(z)|\leq C,
\end{equation}
where \(D\) denotes the real differential, then
\[
 |H_z|\geq(cN|p'|-C)|e^{Np}|,\qquad
 |H_{\bar z}|\leq C|e^{Np}|.
\]
Consequently, the Jacobian is positive and
\(\|\mu_H\|_\infty=O(1/N)\) on \(E\) for all sufficiently large
\(N\). In applying this observation, the coordinate in the range
will be specified whenever it is needed.

\section{Construction of an Auxiliary Meromorphic Function}\label{sec3}

In this section, we construct a Jordan domain \(D\) in the
\(Z\)-plane and a meromorphic function \(R\) in \(D\). The boundary of \(D\)
consists of two arcs \(A\) and \(P\) with common end points
\(Z_1,Z_2\). We use \(A\) and \(P\) also for the corresponding arcs
of the unit circle under the exterior conformal mapping
\[
 \psi(w)=cw+c_0+O(1/w),\quad |w|>1,\quad c>0,
\]
from \(\{|w|>1\}\) onto \(\sph\setminus\overline D\).
The meaning will be clear from the context. Write
\(\psi(\omega_j)=Z_j\), \(j=1,2\). At an interior point of either
arc we continue \(R\) analytically across the arc and put
\begin{equation}\label{eq3.1}
 h(\theta)=\frac{\delta(\theta)}{m_0}
 \left.\frac{\partial}{\partial u}
 \log|R(\psi(ue^{i\theta}))|\right|_{u=1+},
 \qquad
 \delta(\theta)=
 \begin{cases}
  1,& e^{i\theta}\in A,\\
 -1,& e^{i\theta}\in P .
 \end{cases}
\end{equation}
Here \(m_0\) is a positive integer. We set \(\delta=0\) at the
two end points.

\begin{lem}\label{le3.1}
There exist \(D,R,m_0\) as above, a point \(s\in D\) and positive
numbers \(b,\beta\) satisfying the following conditions.
\begin{itemize}
\item[{\rm (i)}] The arcs are analytic except at their common end
points, at which the interior angles of \(D\) are \(2\pi/3\).
The function \(R\) has precisely one distinct zero \(s\) in \(D\),
finitely many poles and finitely many critical points there.
Moreover, \(|R|=1\) on \(\partial D\), and \(R'\ne0\) on the open
arcs.
\item[{\rm (ii)}] We have
\begin{equation}\label{eq3.2}
 \min_{Z\in A}\Im Z>\Im s+2b,\qquad
 |R(Z)|<1\quad (Z\in D,\ |\Im(Z-s)|\leq 2b).
\end{equation}
\item[{\rm (iii)}] The function \(h\) extends continuously to the
end points with value zero, and
\begin{equation}\label{eq3.3}
            h(\theta)>\beta+2c\cos\theta,\qquad \theta\in\T .
\end{equation}
\item[{\rm (iv)}] In a neighbourhood of \(Z_j\) there is a
conformal coordinate \(\eta_j\), \(\eta_j(Z_j)=0\), such that
\begin{equation}\label{eq3.4}
        \log\frac{R(Z)}{R(Z_j)}=\eta_j(Z)^{3/2},\qquad Z\in D,
\end{equation}
where the logarithm tends to zero at \(Z_j\) and a determination of
the power is chosen in \(D\).
\end{itemize}
\end{lem}

\begin{proof}
We divide the proof into four steps.

\smallskip
\noindent\emph{Step 1. Construction of the two arcs.}
Let \(a>0\) be sufficiently small. The mapping
\(\psi_0(w)=w+ia/w\) maps \(\{|w|>1\}\) conformally onto the
exterior of an ellipse. Since
\[
 \Im\psi_0(e^{i\theta})=\sin\theta+a\cos\theta,
\]
its minimum is attained at
\(\theta_0=3\pi/2-\arctan a\), where \(\cos\theta_0<0\).
Take a short closed arc about \(e^{i\theta_0}\), so that the cosine
is strictly negative in a neighbourhood of this arc. Denote its
image by \(P_0\) and the complementary closed arc by \(A_0\).
Choose a point \(s\) inside the ellipse such that
\(\Im s<\min_{Z\in A_0}\Im Z\).

Let \(\varphi_0\) map \(\D=\{t:|t|<1\}\) conformally onto the
interior of the ellipse, with \(\varphi_0(0)=0\) and
\(\varphi_0'(0)>0\). We may suppose that
\(\sup_{\overline\D}|\arg\varphi_0'|<\pi/12\).
Indeed, as \(a\to0\), the normalized maps tend to the identity
locally uniformly in \(\D\). This convergence holds on a fixed
neighbourhood of \(\overline\D\) by reflection. To see the
uniformity, observe that
\[
       (1-a)|t|\leq|\varphi_0(t)|\leq1+a
\]
by Schwarz's lemma applied to the inverse on \(|Z|<1-a\) and
the inclusion of the ellipse in \(|Z|<1+a\).
Thus, on \(3/4<|t|<1\), the branch of \(\psi_0^{-1}\) near the
identity can be applied to \(\varphi_0\) for all small \(a\).
The resulting functions are bounded away from zero and have
modulus one on \(|t|=1\). Reflection in this circle and normality
give the desired convergence, also for the derivatives.

Let \(\xi_1,\xi_2\) be the inverse images of the end points of
\(P_0\) under \(\varphi_0\). For \(0<l<1\), define
\begin{equation}\label{eq3.5}
 \varphi_l(0)=0,\qquad
 \varphi_l'(t)=\varphi_0'(t)
  \prod_{j=1}^2\left(\frac{1-lt/\xi_j}{1-t/\xi_j}\right)^{1/3},
\end{equation}
where each factor is one at zero. Since
\[
 \frac{1-lt/\xi_j}{1-t/\xi_j}=l+\frac{1-l}{1-t/\xi_j}
\]
has positive real part, \(\Re\varphi_l'>0\). Integrating along a
chord shows that \(\varphi_l\) is one-to-one on \(\overline\D\).
The integrals at the end points converge. In fact,
\(|\varphi_l'(t)|\leq C(1-|t|)^{-2/3}\), uniformly in \(l\), so
that radial integration gives uniform convergence to \(\varphi_0\)
on \(\overline\D\) as \(l\to1-\). Near each \(\xi_j\), integration
of \eqref{eq3.5} gives
\begin{equation}\label{eq3.6}
 \varphi_l(t)=\varphi_l(\xi_j)+(t-\xi_j)^{2/3}L_j(t),
 \qquad L_j(\xi_j)\ne0,
\end{equation}
where \(L_j\) is holomorphic near \(\xi_j\).

By Rad\'o's convergence theorem for Jordan domains, applied after
inversion, the normalized exterior boundary correspondences also
converge uniformly, see \cite{P1992}. Fix \(l\) sufficiently close
to one. The new domain \(D\) contains \(s\), and its arcs \(A,P\)
satisfy
\[
       \min_A\Im Z>\Im s,\qquad
       \cos\theta<0\quad\hbox{in a neighbourhood of }
                         \psi^{-1}(P).
\]
Precomposing \(\varphi_l\) with an automorphism of \(\D\), we
obtain a mapping \(\varphi\) with \(\varphi(0)=s\). We keep the
notation \(\xi_j\) for the new prevertices. Formula \eqref{eq3.6}
continues to hold with the corresponding changes.

We shall need the following estimates as \(w\to\omega_j\) from the
exterior of the unit disc,
\begin{equation}\label{eq3.7}
 |\psi(w)-Z_j|\asymp |w-\omega_j|^{4/3},\,
 |\psi'(w)|\asymp |w-\omega_j|^{1/3},\,
 \left|\frac{\psi''(w)}{\psi'(w)}\right|
     =O\left(\frac1{|w-\omega_j|}\right).
\end{equation}
Indeed, the transformation \((Z-Z_j)^{3/4}\), with the branch
taken in the exterior angle, takes the two sides into a single
\(C^{2,\alpha}\) arc, \(0<\alpha<1\). To verify this, put
\(t=\xi_j e^{iu}\) in \eqref{eq3.6} and use the parameter
\(v=\operatorname{sgn}(u)\sqrt{|u|}\). The two expansions in
the new coordinate are \(C_jv+O(v^3)\) with the same
\(C_j\ne0\), and are analytic on each side up to \(v=0\).
The estimates in \eqref{eq3.7} now follow from the local
Kellogg--Warschawski theorem \cite{P1992} and the chain rule.
Here \(X\asymp Y\) means that \(X/Y\) is bounded above and below
by positive constants.

\smallskip
\noindent\emph{Step 2. Choice of the normal derivative.}
Write
\[
   \psi(e^{i\theta})=\varphi(e^{i\lambda(\theta)}),
   \qquad \lambda(\theta+2\pi)=\lambda(\theta)+2\pi,
\]
where \(\lambda\) is increasing. By \eqref{eq3.6} and
\eqref{eq3.7}, \(\lambda'>0\) off the two prevertices and
\(\lambda'(\theta)\asymp |e^{i\theta}-\omega_j|\) near them.
Choose \(\beta>0\) so small that
\(q(\theta)=\beta+2c\cos\theta\) is strictly negative on a
neighbourhood of \(\psi^{-1}(P)\).
There is a positive smooth \(2\pi\)-periodic function \(b_0\) such
that
\begin{equation}\label{eq3.8}
 \delta(\theta)b_0(\lambda(\theta))\lambda'(\theta)>q(\theta)
\end{equation}
with a uniform positive margin. In fact, we can take \(b_0\)
sufficiently small and constant on the inverse image of \(P\)
under \(\varphi\), and sufficiently large on the compact part
of the other arc on which \(q\geq0\). We make the transitions
on the latter arc where \(q<0\).

For \(t,p\in\D\), put
\[
   B_p(t)=\frac{t-p}{1-\bar p t},\qquad
   g(t,p)=\log\frac{1}{|B_p(t)|}.
\]
Choose a rational number \(M>\max b_0\). For \(0<r<1\), let
\[
 V_r(t)=M\log\frac1{|t|}-
 \frac1{2\pi}\int_0^{2\pi} g(t,re^{iu})(M-b_0(u))\,du.
\]
The mean of \(g(t,re^{iu})\) with respect to \(u\) is
\(\log(1/\max\{r,|t|\})\). Since \(g\geq0\), we have
\begin{equation}\label{eq3.9}
           V_r(t)\geq(\min b_0)\log\frac1{|t|}.
\end{equation}
The inward normal derivative of \(V_r\) on \(\partial\D\) is
the Poisson integral of \(b_0\) at radius \(r\). It tends uniformly
to \(b_0\) as \(r\to1-\). Fix \(r\) sufficiently close to one
so that \eqref{eq3.8} still holds for this normal derivative.

\smallskip
\noindent\emph{Step 3. Replacement of the integral by a finite sum.}
We show that there are distinct \(p_\nu\) on \(|t|=r\) and
positive rational numbers \(c_\nu\) for which
\begin{equation}\label{eq3.10}
 V(t)=M\log\frac1{|t|}-\sum_{\nu=1}^n c_\nu g(t,p_\nu)
\end{equation}
has the required inward derivative and is positive on
\[
             E=\{t\in\D:\Im\varphi(t)=\Im s\}.
\]
The last assertion requires some care because of the logarithmic
singularities of the summands.

The real analytic function \(u\mapsto\Im\varphi(re^{iu})-\Im s\)
is nonconstant and has mean zero since \(\varphi(0)=s\).
It thus has a nonempty finite set of zeros on the circle.
Let \(m\) be the largest of their multiplicities. Partition the
circle into \(n\) equal intervals and translate the partition so
that the midpoints \(u_\nu\) have distance at least \(a'_1/n\)
from all these zeros. Such a translation exists, since the excluded
lengths in one period of the translation have sum less than
\(2\pi/n\) when \(a'_1>0\) is sufficiently small. For
\(p_\nu=re^{iu_\nu}\), it follows that
\[
 |\Im\varphi(p_\nu)-\Im s|\geq a'_2 n^{-m},\qquad
 \dist(p_\nu,E)\geq a'_3 n^{-m}.
\]
For the second inequality we use the boundedness of \(\varphi'\)
in a fixed neighbourhood of \(|t|=r\).

Take first \(c_\nu=(M-b_0(u_\nu))/n\). The error in replacing the
integral by the sum is \(O((\log n)/n)\), uniformly for
\(t\in E\). Indeed, only \(\log|t-re^{iu}|\) requires an estimate.
For \(||t|-r|<r/2\), the intervals within \(4\pi/n\) of \(\arg t\)
contribute \(O((\log n)/n)\), both to the integral and to the
sum, by the preceding separation and the integrability of
\(\log|u|\) at zero. On the remaining intervals the derivative of
the kernel in \(u\) is bounded by a constant times the reciprocal
of the angular distance from \(\arg t\). Thus the total error there
is at most
\[
                 \frac{C}{n}\sum_{\nu=1}^n\frac1\nu.
\]
Away from \(||t|-r|<r/2\) the kernels are smooth with uniform
bounds. In a closed collar of \(\partial\D\) disjoint from
\(|t|=r\), the convergence holds also for the first derivatives.

It follows from \eqref{eq3.9} and the convergence in this collar
that \(V>0\) on \(E\) for large \(n\). In the collar we use
\(V=0\) on \(\partial\D\) and the strictly positive inward
derivative. We now fix \(n\) and approximate the \(c_\nu\) by
positive rational numbers. The normal derivative can be kept above \((\min b_0)/2\)
and the strict inequality in \eqref{eq3.8} persists for this
derivative. Positivity on \(E\) is preserved, since the points \(p_\nu\) have positive distance from \(E\), and the
term \(M\log(1/|t|)\) tends to infinity at zero. By compactness
away from zero and the boundary collar, \(V\) remains positive
in \(\D\) for \(|\Im(\varphi(t)-s)|\leq 3b\) with some \(b>0\).
Decrease \(b\), if necessary, so that \(\min_A\Im Z>\Im s+3b\).

Let \(m_0\) be a common denominator of \(M,c_1,\ldots,c_n\), and
define
\begin{equation}\label{eq3.11}
 R(\varphi(t))=\frac{t^{m_0M}}
  {\displaystyle\prod_{\nu=1}^n B_{p_\nu}(t)^{m_0c_\nu}}.
\end{equation}
Then \(\log|R(\varphi(t))|=-m_0V(t)\). The chain rule gives
\[
 h(\theta)=\delta(\theta)
   \frac{\partial V}{\partial n_{\rm in}}(e^{i\lambda(\theta)})
      \lambda'(\theta),
\]
where \(n_{\rm in}\) denotes the inward unit normal. This proves
\eqref{eq3.3}. The right-hand side of \eqref{eq3.11} is a rational
function whose derivative is nonzero on \(\partial\D\). In
particular, the number of critical points in \(D\) is finite.

\smallskip
\noindent\emph{Step 4. A change of variable at the two end points.}
It remains to prove \eqref{eq3.4}. We give the details, since an
asymptotic equality at the end points would not suffice for the
continuation used below.

Write \(\zeta=Z-Z_j\). By \eqref{eq3.6}, \(t-\xi_j\) is a
holomorphic function of \(\zeta^{3/2}\) with nonzero derivative at
zero. By \eqref{eq3.11} the same is true of
\(\log(R(Z)/R(Z_j))\). Thus in a sector slightly larger than the
interior angle, with a suitable choice of powers,
\begin{equation}\label{eq3.12}
 \eta(Z)=\left(\log\frac{R(Z)}{R(Z_j)}\right)^{2/3}
       =a_j\zeta+\zeta^{5/2}H_j(\zeta^{3/2}),\qquad a_j\ne0,
\end{equation}
where \(H_j\) is holomorphic at zero. Extend \(\eta\) to a full
disc about \(Z_j\) by multiplying the second term on the right by
a smooth function of \(\arg\zeta\) equal to one on a smaller
sector containing both sides and the interior angle, and equal
to zero outside the original sector. The extended mapping is a
\(C^1\) diffeomorphism near \(Z_j\). For its complex dilatation
\(\mu_j\), differentiation of \eqref{eq3.12} gives
\[
          |\mu_j|=O(|\zeta|^{3/2}),\qquad
          |D\mu_j|=O(|\zeta|^{1/2}).
\]
Let \(\mu\) agree with \(\mu_j\) in \(|\zeta|\leq l_0\) at each
end point and vanish outside the discs \(|\zeta|<2l_0\), using
smooth radial cutoffs with derivatives \(O(1/l_0)\). The two
estimates remain valid with constants independent of \(l_0\).
In particular, \(\mu=0\) in \(D\) and across each open side.

Let \(\Gamma\) be the normalized solution of the Beltrami equation
with coefficient \(\mu\), fixing \(0,1,\infty\). As \(l_0\to0\),
\(\Gamma\) tends to the identity in \(C^1\) on compact subsets of
\(\C\). We recall the argument for this assertion. The coefficients
have support in a fixed compact set and tend to zero in
\(C^\alpha\), \(0<\alpha<1\). If \(\mathcal S\) and \(\mathcal C\)
denote the Beurling and Cauchy transforms, respectively, the
principal solution is \(Z+\mathcal C u\), where
\(u=\mu+\mu\mathcal S u\). The H\"older estimate for the Beurling
transform on functions supported in a fixed disc and the Neumann
series give \(\|u\|_{C^\alpha}=o(1)\), see \cite{AIM2009}.
An affine normalization gives the assertion. Since \(\eta\) and
\(\Gamma\) have the same complex dilatation near \(Z_j\),
\(\eta\circ\Gamma^{-1}\) is conformal there. Thus the domain
\(\Gamma(D)\) and the function \(R\circ\Gamma^{-1}\) satisfy
\eqref{eq3.4}.

We verify that the strict inequality \eqref{eq3.3} is preserved.
For \(|w|>1\), put
\[
 \nu(w)=\mu(\psi(w))\frac{\overline{\psi'(w)}}{\psi'(w)}.
\]
It follows from \eqref{eq3.7} that near \(\omega_j\),
\[
          |\nu(w)|=O(|w-\omega_j|^2),\qquad
          |D\nu(w)|=O(|w-\omega_j|).
\]
Extend \(\nu\) to \(\D\) by
\(\nu(w)=(w/\bar w)^2\overline{\nu(1/\bar w)}\), setting it equal
to zero at zero and on the unit circle. Its \(C^\alpha\) norm
tends to zero. The normalized solution \(\Xi\) fixing \(0,1,\infty\)
preserves the unit circle by uniqueness and tends to the identity
in \(C^1\) near this circle. An exterior map of the new domain is
\(\Gamma\circ\psi\circ\Xi^{-1}\). Its leading coefficient tends to \(c\) by the Laurent coefficient
formula on \(|w|=2\). Thus a pre-rotation tending to the identity
makes this coefficient positive.

If \(\theta_*\) is the new parameter corresponding to \(\theta\),
then \(\theta_*=\theta+o(1)\) and
\(d\theta_*/d\theta=1+o(1)\) uniformly. On the open arcs \(\Xi\)
is conformal across the circle, so the new function \(h_*\) satisfies
\[
                 h_*(\theta_*)\,d\theta_*=h(\theta)\,d\theta .
\]
The identity extends continuously to the end points. This proves
\eqref{eq3.3} for all small \(l_0\). The extra margin \(3b\) in
Step~3 gives \eqref{eq3.2} with \(2b\) after the change of
variable. We now fix \(l_0\) and use the original notation for
the resulting domain, mappings and point \(s\). This completes the
proof of Lemma~\ref{le3.1}.
\end{proof}

\section{Two Harmonic Functions in the Exterior Domain}\label{sec4}

Let \(D,R,s,b,\beta\) be given by Lemma~\ref{le3.1}. For a
sufficiently small positive rational number \(\epsilon\), put
\begin{equation}\label{eq4.1}
 \begin{aligned}
 z&=1+\epsilon Z,\qquad D_\epsilon=1+\epsilon D,\qquad
 s_\epsilon=1+\epsilon s,\\
 \Psi(w)&=1+\epsilon\psi(w),\qquad
 R_\epsilon(z)=R((z-1)/\epsilon),\qquad \gamma=\epsilon\beta .
 \end{aligned}
\end{equation}
We denote the images of \(A,P,Z_j\) by \(A_\epsilon,P_\epsilon,z_j\),
respectively. We choose \(\epsilon\) so small that
\(\gamma<1/10\) and \(\overline{D_\epsilon}\) lies in the interior
of \(\cK\). Since
\[
               \arg(1+\epsilon Z)=\epsilon\Im Z+O(\epsilon^2)
\]
uniformly on \(\overline D\), we can choose intervals
\(J_1\Subset J_2\) about \(\arg s_\epsilon\) such that
\begin{equation}\label{eq4.2}
 A_\epsilon\cap\Omega(\overline{J_2})=\emptyset,\qquad
 |R_\epsilon(z)|<1,\quad z\in D_\epsilon\cap\Omega(\overline{J_2}).
\end{equation}
For example, the half lengths may be taken to be \(\epsilon b/4\)
and \(\epsilon b/2\), respectively. Choose a small closed disc
\(D_s\) centred at \(s_\epsilon\), contained in
\(D_\epsilon\cap\Omega(J_1)\), such that \(R_\epsilon\) is
holomorphic there and \(R_\epsilon R_\epsilon'\ne0\) on
\(D_s\setminus\{s_\epsilon\}\).

We next construct a harmonic function \(L\) in an exterior
neighbourhood of \(\partial D_\epsilon\). On continuing from the
open arcs, put
\begin{equation}\label{eq4.3}
 L(z)=
 \begin{cases}
  \displaystyle\frac{\epsilon}{m_0}\log|R_\epsilon(z)|,
                       &\text{near } A_\epsilon,\\[4pt]
  \displaystyle-\frac{\epsilon}{m_0}\log|R_\epsilon(z)|,
                       &\text{near } P_\epsilon .
 \end{cases}
\end{equation}
These functions agree on continuation through the exterior angle
at each end point. Indeed, the two continuations of the logarithm
in \eqref{eq3.4}, taken from opposite sides through this angle,
differ by the factor \(e^{3\pi i}=-1\). Hence \(L\) is single-valued
and harmonic in
\[
       \cA(t_0)=\{\Psi(w):1<|w|<1+t_0\}
\]
for some \(t_0>0\). Decreasing \(t_0\), we may assume that this
set is contained in the interior of \(\cK\) and that \(\nabla L\)
does not vanish there. The latter assertion follows from
\eqref{eq3.4} near each end point and from \(R'\ne0\) on the
remaining compact arcs. Moreover, \(L=0\) on \(\partial D_\epsilon\)
and
\begin{equation}\label{eq4.4}
 \left.\frac{\partial}{\partial u}
                L(\Psi(ue^{i\theta}))\right|_{u=1+}=\epsilon h(\theta).
\end{equation}
At the end points this follows by continuity. In fact,
\(L\circ\Psi=O(|w-\omega_j|^2)\) and
\(D(L\circ\Psi)=O(|w-\omega_j|)\), by \eqref{eq3.4} and
\eqref{eq3.7}. The estimates for \(\psi,\psi'\) in
\eqref{eq3.7} are preserved by the \(C^1\) changes in Step~4.

Let \(\Psi(W_0)=0\). Then
\(W_0=-1/(c\epsilon)+O(1)\). For \(|w|>1\) define
\begin{equation}\label{eq4.5}
 U_0(\Psi(w))=\log\left|\frac{w-W_0}{1-\overline{W_0}w}\right|
                           +(1+\gamma)\log|w|.
\end{equation}
This function vanishes on \(|w|=1\). The differences
\(U_0(z)-\log|z|\) near zero and
\(U_0(z)-(1+\gamma)\log|z|\) near infinity are harmonic at the
respective points. A direct calculation gives
\begin{align}\label{eq4.6}
 \left.\frac{\partial}{\partial u}U_0(\Psi(ue^{i\theta}))
 \right|_{u=1+}
 &=1+\gamma-\frac{|W_0|^2-1}{|e^{i\theta}-W_0|^2}\notag\\
 &=\epsilon(\beta+2c\cos\theta)+O(\epsilon^2)
\end{align}
uniformly in \(\theta\). By \eqref{eq3.3}, \eqref{eq4.4} and
\eqref{eq4.6}, fixing \(\epsilon\) sufficiently small and then
decreasing \(t_0\), we obtain
\begin{equation}\label{eq4.7}
 \frac{\partial}{\partial u}(L-U_0)(\Psi(ue^{i\theta}))
                      \geq c_4\epsilon,\qquad 1\leq u\leq 1+t_0,
\end{equation}
where \(c_4>0\). All choices in \eqref{eq4.1} and \eqref{eq4.2}
are now fixed.

\begin{lem}\label{le4.1}
There exist \(0<t_1<t_2<t_0\), a real number \(b_1\) and a finite
signed measure \(\sigma=\sigma_i+\sigma_e\), supported in the
interior of \(\cK\), such that
\begin{equation}\label{eq4.8}
  L(z)=b_1+\log|z|+\int\log|1-z/a|\,d\sigma(a),\qquad z\in Q,
\end{equation}
where \(Q=\{\Psi(w):1+t_1\leq |w|\leq1+t_2\}\).
The supports of \(\sigma_i\) and \(\sigma_e\) lie in the bounded
and unbounded components of \(\C\setminus Q\), respectively.
Moreover, \(\sigma_e\leq0\) and
\begin{equation}\label{eq4.9}
 \sigma_i(\C)=\tau:=\frac{\epsilon}{2\pi}
             \int_0^{2\pi}h(\theta)\,d\theta>\gamma,\qquad
 \sigma_e(\C)=\gamma-\tau .
\end{equation}
\end{lem}

\begin{proof}
Choose \(0<\sigma_0<c_4\epsilon t_0\) and put
\[
 U(z)=\min\{L(z),U_0(z)+\sigma_0\},\qquad z\in\cA(t_0).
\]
Outside the outer boundary of this annulus set \(U=U_0+\sigma_0\).
By \eqref{eq4.7}, the two functions agree on a smooth Jordan curve
given in the \(w\)-plane by a radial graph. The function \(U\)
equals \(L\) in a smaller annulus \(\cA(t_3)\). Choose
\(0<t_1<t_2<t_3\). Extend \(U\) smoothly into the bounded component
of the complement of \(\cA(t_3)\) after changing it for
\(1<|w|<1+t_1/2\). For example, multiply \(L(\Psi(w))\) by a
smooth radial cutoff which is one for \(|w|\geq1+t_1/2\) and
zero for \(|w|\leq1+t_1/4\), and put \(U=0\) inside the inner
curve. This avoids any differentiation at \(z_1,z_2\).

In the sense of distributions write
\[
                 (2\pi)^{-1}\Delta U=\delta_0+\sigma_i+\sigma_e .
\]
The change just made gives the smooth density of \(\sigma_i\).
The measure \(\sigma_e\) is supported on the curve \(L=U_0+\sigma_0\).
It is nonpositive, since the minimum of two harmonic functions
is superharmonic. More explicitly, its density with respect to
arc length is \(-|\nabla(L-U_0)|/(2\pi)\).
By Green's formula and conformal invariance of the normal flux,
\[
 \sigma_i(\C)=\frac1{2\pi}
 \int_0^{2\pi}u\frac{\partial}{\partial u}
                     L(\Psi(ue^{i\theta}))\,d\theta,\qquad
                   1+t_1\leq u\leq 1+t_2.
\]
The integral is independent of \(u\) down to \(u=1\). Now
\eqref{eq4.4} and \eqref{eq3.3} give \(\sigma_i(\C)=\tau>\gamma\).
The flux on a large circle, divided by \(2\pi\), is \(1+\gamma\)
by \eqref{eq4.5}. This gives \eqref{eq4.9}.

Finally, subtract \(\log|z|+\int\log|1-z/a|\,d\sigma(a)\)
from \(U\). The difference is harmonic in the plane and bounded
at infinity by the equality of the masses. Hence it is a real
constant \(b_1\). Restricting to \(Q\) proves \eqref{eq4.8}.
\end{proof}

\section{The Construction near the Two Arcs}\label{sec5}

Let \(d\) be the denominator of \(\epsilon/m_0\) in lowest terms.
Throughout this section \(N\in d\mathbb N\) and
\begin{equation}\label{eq5.1}
                       m=N\epsilon/m_0 .
\end{equation}
Retain \(t_3\) from the proof of Lemma~\ref{le4.1}.
Let \(D(u)\) denote the bounded domain enclosed by
\(\{\Psi(w):|w|=1+u\}\). Thus \(D_\epsilon\subset D(t_1)\) and
\(Q=\overline{D(t_2)}\setminus D(t_1)\).

\begin{lem}\label{le5.1}
For all sufficiently large \(N\), there exists a quasimeromorphic
mapping \(F_N\) on a neighbourhood of \(\overline{D(t_2)}\) with
\(\|\mu_{F_N}\|_\infty=O(1/N)\) such that
\begin{align}
 |F_N(z)|&\geq e^{-CN},\quad
         z\in\overline{D(t_2)}\cap\Omega(J_2),\label{eq5.2}\\
 B(F_N,\overline{D(t_2)}\setminus D_s)&\leq C,\qquad
 B(F_N,D_s)\leq CN. \label{eq5.3}
\end{align}
In a neighbourhood of \(D_s\), \(F_N=1+R_\epsilon^m\).
On a neighbourhood of \(Q\), \(F_N\) is smooth and nonvanishing,
and
\begin{equation}\label{eq5.4}
 \log|F_N|=NL,\qquad d\arg F_N=N\,{*}dL+O(1),
\end{equation}
where \({*}dL=-L_y\,dx+L_x\,dy\) for \(z=x+iy\), and the
coefficients of the error term are uniformly bounded.
\end{lem}

\begin{proof}
The two formulas used on the arcs are
\begin{equation}\label{eq5.5}
                     1+E,\qquad \frac1{1-E},
\end{equation}
where \(E\) is \(R_\epsilon^m\) multiplied by a factor of modulus
one. They agree to the first order at \(E=0\). On \(|E|=1\), the first formula vanishes at \(E=-1\), while
the second has a pole at \(E=1\). The change from one formula to the other at \(z_1,z_2\)
is the main point of the proof.

\smallskip
\noindent\emph{Step 1. The choice of the arguments.}
By \eqref{eq3.4}, after multiplying the coordinate by a constant
and choosing a branch, we have at one end point
\begin{equation}\label{eq5.6}
  \frac{\epsilon}{m_0}\log\frac{R_\epsilon(z)}{R_\epsilon(z_j)}
        =p(\xi):=\frac43\xi^{3/2},\qquad
           \frac{\pi}{3}<\arg\xi<\pi ,
\end{equation}
where \(\xi=\xi(z)\) is conformal, \(\xi(z_j)=0\), and the rays
\(\arg\xi=\pi/3,\pi\) correspond to \(A_\epsilon,P_\epsilon\),
respectively. Indeed, the two sides are consecutive rays on which
\(\Re p=0\), and \(\Re p<0\) on the interior side by the positive
inward derivative of \(V\). At the other end point the order of
the two sides is reversed. There we take the reflected sector
\(-\pi<\arg\xi<-\pi/3\) and the reflected branches. All the
formulas below for this second sector are obtained by conjugating
both the argument and the value of the functions in the first
sector.

Choose two disjoint coordinate discs about the end points, with
closures in \(D(t_1)\), disjoint from \(\Omega(\overline{J_2})\)
and \(D_s\). We may take them so small that \(R_\epsilon\) has
no zero, pole or critical point in their intersection with
\(D_\epsilon\). Set
\begin{equation}\label{eq5.7}
            E=e^{i\chi_N}R_\epsilon^m,\qquad
            \chi_N=\sum_{j=1}^2 \alpha_{j,N}\chi_j,
\end{equation}
where the \(\chi_j\) are fixed smooth functions supported in
these discs and equal to one in smaller discs. Take
\(\alpha_{j,N}\in[-\pi,\pi]\) such that
\[
 e^{i\alpha_{j,N}}R_\epsilon(z_j)^m=q_j,\qquad
 q_j=-i\ \text{in \eqref{eq5.6}},\qquad
 q_j=i\ \text{in the reflected sector}.
\]
In the smaller discs we have \(E=q_j e^{Np(\xi)}\). The functions
\(\chi_N\) have uniformly bounded first derivatives.

On the exterior side of the two arcs, continue the powers in
\eqref{eq5.7} and put
\begin{equation}\label{eq5.8}
 B_N=E\quad\text{on the side of } A_\epsilon,\qquad
 B_N=-1/E\quad\text{on the side of } P_\epsilon.
\end{equation}
Near an end point, continuation of \(p\) through the exterior
angle changes its sign relative to the other determination.
Since \(-1/q_j=q_j\), the two expressions agree there, where
\(\chi_j=1\). More precisely, we can first continue
\(e^{Np}\) in the exterior sector from the side of \(A_\epsilon\).
On the side of \(P_\epsilon\) the result is the reciprocal of the
power normalized to have value one at \(z_j\).
In the rest of the collar the two sides can be kept separate.
This defines a nonzero function just outside the boundary with
\(\log|B_N|=NL\).

For clarity, we describe its extension up to and across \(Q\).
On removing the factors \(e^{i\chi_N}\) and \(e^{-i\chi_N}\)
in \eqref{eq5.8}, the two holomorphic expressions can differ by
a constant of modulus one upon going round the collar. We shall
take account of this possible period explicitly.

On the universal covering of \(1<|w|<1+t_3\), with coordinates
\((u,\theta)\), \(w=ue^{i\theta}\), let \(\widetilde L\) be a
harmonic conjugate of \(L\circ\Psi\). Its increment when
\(\theta\) increases by \(2\pi\) is \(2\pi\tau\), by
\eqref{eq4.9}. On a sufficiently thin collar \(1<u<1+t_*\),
\(t_*<t_1\), write
\begin{equation}\label{eq5.9}
 B_N(\Psi(ue^{i\theta}))=
 \exp\{NL(\Psi(ue^{i\theta}))+iN\widetilde L(u,\theta)
                                     +i v_N(u,\theta)\}.
\end{equation}
A real lift \(v_N\) exists on the covering. On any closed
subannulus of this thin collar its differential is bounded
independently of \(N\). In fact, by \eqref{eq5.7} and
\eqref{eq5.8}, it is locally \(d\chi_N,-d\chi_N\) or zero in
the corresponding coordinates. If \(M_N\) is the winding number
of \(B_N\) on a positively oriented circle in this collar, then
\begin{equation}\label{eq5.10}
 v_N(u,\theta+2\pi)-v_N(u,\theta)=2\pi(M_N-N\tau),\qquad
                         M_N=N\tau+O(1).
\end{equation}
Take a smooth function \(u\mapsto\lambda_0(u)\) with values in
\((1,1+t_*)\), equal to \(u\) for \(1<u<1+t_*/3\) and constant
for \(u>1+2t_*/3\). Use \(v_N(\lambda_0(u),\theta)\) in
\eqref{eq5.9} to extend \(B_N\) to \(1<u<1+t_3\). By
\eqref{eq5.10}, the exponential is single-valued. The new
differential of the correction is uniformly bounded on each fixed
closed subannulus. This proves \eqref{eq5.4} for \(B_N\).
Since \(\nabla L\ne0\), \eqref{eq2.6} applies on such subannuli.
Away from the two end point discs, \(|\nabla L|\) also has a
positive lower bound up to the remaining closed boundary arcs,
and there the original phase corrections have bounded derivatives.
In particular, the extension introduces no branch points. This
argument allows \(N\tau\) to be nonintegral.

\smallskip
\noindent\emph{Step 2. The mapping away from the end points.}
Take \(r_0>0\) so small that \(|\xi|\leq 3r_0\) in each coordinate
is in the region where \(\chi_j=1\), and the exterior parts of
these discs lie in \(1<|w|<1+t_*/3\). We first define a mapping
\(F^0\) outside \(|\xi|<r_0\) at the two end points. In the
interior of \(D_\epsilon\), away from a thin neighbourhood of
\(P_\epsilon\), put \(F^0=1+E\). In the exterior, away from thin
neighbourhoods of the arcs, put \(F^0=B_N\). In neighbourhoods
of the two arcs take, respectively,
\begin{equation}\label{eq5.11}
 \begin{array}{ll}
 A_\epsilon:\quad F^0=1+E=1+B_N &\text{on the exterior side},\\[2pt]
 P_\epsilon:\quad F^0=1/(1-E)=B_N/(1+B_N)
                                      &\text{on the exterior side}.
 \end{array}
\end{equation}
Here the expressions in \(E\) are used on both sides of the arcs.
All the exterior transitions are made in \(1<|w|<1+t_*/3\).

We specify the interpolations. On the interior side of
\(P_\epsilon\), and on the exterior sides of \(A_\epsilon\) and
\(P_\epsilon\), respectively, use
\begin{equation}\label{eq5.12}
 1+E+\lambda\frac{E^2}{1-E},\qquad
 B_N+\lambda,\qquad
 B_N-\lambda\frac{B_N^2}{1+B_N},
\end{equation}
where each \(\lambda\) is a smooth cutoff, equal to one toward
the arc and zero away from the arc. On the three closed transition
regions, respectively, we have
\begin{equation}\label{eq5.13}
        |E|\leq e^{-cN},\qquad |B_N|\geq e^{cN},\qquad
        |B_N|\leq e^{-cN}.
\end{equation}
Indeed, these regions may be chosen at positive distances from
the arcs in neighbourhoods where the normal derivatives have
strict signs. They avoid \(D_s\), all zeros, poles and critical
points of \(R_\epsilon\), and the neighbourhood of \(A_\epsilon\)
avoids \(\Omega(\overline{J_2})\). In \(r_0\leq|\xi|\leq 2r_0\)
we take the neighbourhoods in \eqref{eq5.11} to be sectors of
angular half width \(3\delta\) about the corresponding rays, and
complete the transitions by half width \(4\delta\), where
\(0<\delta<\pi/30\) is fixed and sufficiently small.
Such neighbourhoods extend along the remaining compact subarcs
by using a smooth positive width in a normal coordinate. The
inequalities \eqref{eq5.13} in the sectors follow directly from
\eqref{eq5.6}.

In the first transition in \eqref{eq5.12} apply \eqref{eq2.6} to
\(F^0-1\), and in the other two transitions apply it to \(F^0\).
For example, the additional factor in \(F^0-1\) is
\(1+\lambda E/(1-E)\), whose difference from one and whose
derivative are \(O((1+N)e^{-cN})\). In \eqref{eq5.11} the
transformations of \(E\) are fractional linear, so that the
estimate for the complex dilatation is valid also at the poles.
Thus all these changes introduce no branch points for large \(N\)
and give complex dilatation \(O(1/N)\). The same conclusion holds
in the support of \(d\chi_N\) by \eqref{eq2.6}.

\smallskip
\noindent\emph{Step 3. The mapping at an end point.}
Let \(\omega=e^{2\pi i/3}\) and let \(\Ai\) be the Airy function.
Set
\[
 Y_j(t)=\omega^j\Ai(\omega^jt),\qquad j=0,1,2,\qquad
 H(t)=-\frac{Y_1(t)}{Y_0(t)}.
\]
The functions \(Y_j\) satisfy \(Y_j''=tY_j\) and
\(Y_0+Y_1+Y_2=0\), see \cite[\S9.2]{Olver}.
The Wronskian of \(Y_0,Y_1\) is a nonzero constant, as is seen by
putting \(t=0\). Hence \(H\) is locally univalent in \(\C\),
including at its poles, which are simple.

Put \(T=4t^{3/2}/3\), taking the argument of \(t\) in the indicated
interval in each of the following formulas. We have
\begin{equation}\label{eq5.14}
 \begin{aligned}
 H(t)-1&=-i e^T(1+O(|t|^{-3/2})),&
               -\pi/3&<\arg t<\pi,\\
 H(t)&=-i e^T(1+O(|t|^{-3/2})),&
                 -\pi&<\arg t<\pi/3,\\
 1/H(t)-1&=i e^T(1+O(|t|^{-3/2})),&
                  \pi/3&<\arg t<5\pi/3 .
 \end{aligned}
\end{equation}
The estimates are uniform in closed subsectors. In fact, using
\(H-1=Y_2/Y_0\), \(H=-Y_1/Y_0\), \(1/H-1=Y_2/Y_1\), we obtain
\eqref{eq5.14} from the asymptotic formula \cite[\S9.7]{Olver}
\[
 \Ai(t)=\frac{t^{-1/4}}{2\sqrt{\pi}}
       e^{-2t^{3/2}/3}\big(1+O(|t|^{-3/2})\big),
                \qquad |\arg t|\leq\pi-\delta .
\]
For example, in the last sector the principal arguments in
\(Y_2,Y_1\) are \(\arg t-2\pi/3,\arg t-4\pi/3\), respectively.
This gives the factor \(\omega e^{-\pi i/6}=i\).

In the coordinate \eqref{eq5.6} put \(H_N=H(N^{2/3}\xi)\).
Thus \(T=Np(\xi)\). In \(r_0\leq|\xi|\leq2r_0\) the relative
errors in \eqref{eq5.14} and their first derivatives with respect
to \(\xi\) are \(O(1/N)\) on closed subsectors. For the derivatives,
apply Cauchy's estimate to the relative errors on slightly larger
subsectors and a slightly larger annulus.

Take \(F_N=H_N\) for \(|\xi|\leq r_0\) and \(F_N=F^0\) for
\(|\xi|\geq2r_0\). To define \(F_N\) in between, let
\(\lambda=\lambda(|\xi|)\) be smooth, zero near \(r_0\) and one
near \(2r_0\). Consider the two expressions
\begin{equation}\label{eq5.15}
 F_1=(1-\lambda)H_N+\lambda F^0,\qquad
 F_2=\left(\frac{1-\lambda}{H_N}+\frac{\lambda}{F^0}\right)^{-1}.
\end{equation}
Use \(F_2\) for \(|\arg\xi-\pi|\leq\delta\) and \(F_1\) for
\(|\arg\xi-\pi|\geq2\delta\), where angular distances are taken
modulo \(2\pi\). In the two intermediate sectors use
\(F_N=(1-\lambda_1)F_1+\lambda_1 F_2\), where \(\lambda_1\) is a
smooth angular cutoff equal to one toward the ray \(\arg\xi=\pi\).
The expressions in \eqref{eq5.15} are used only in the indicated
regions, including their overlaps. In the sector where \(F_2\)
is used, \eqref{eq5.14} shows that \(1/H_N\) is holomorphic for
large \(N\), and \(1/F^0=1-E\) is smooth, including at the poles.
Where \(F_1\) is used, \(H_N\) and \(F^0\) are finite. The
estimates below show that \(F_2\) is finite in both overlaps.

We verify the dilatation estimate for this interpolation. In the
sector \(|\arg\xi-\pi|\leq2\delta\), the second formula of
\eqref{eq5.11} holds exactly, so that
\begin{equation}\label{eq5.16}
 \frac{1}{F_2}-1=-E(1+O(1/N)),\qquad E=-i e^{Np(\xi)}
\end{equation}
by the third formula of \eqref{eq5.14}. On the other hand, for
\(F_1\) we have
\begin{equation}\label{eq5.17}
 \begin{aligned}
 F_1-1&=-i e^{Np(\xi)}(1+O(1/N)),
                    &&\pi/3-\delta\leq\arg\xi\leq\pi-\delta,\\
 F_1&=-i e^{Np(\xi)}(1+O(1/N)),
                    &&-\pi+\delta\leq\arg\xi\leq\pi/3-\delta .
 \end{aligned}
\end{equation}
To see this, in the first sector \(F^0-1=E\) except near the
side of \(P_\epsilon\), where the relative error is exponentially
small by \eqref{eq5.12} and the separation from the ray.
In the second sector the exterior expression \(B_N\) is
\(-i e^{Np(\xi)}\) with the indicated argument. Near \(A_\epsilon\)
it is exponentially large, and near \(P_\epsilon\) exponentially
small, as long as the angular distance from the respective ray is
at least \(\delta\). Thus \(F^0/B_N=1+O(e^{-cN})\) in this sector.
The first two formulas of \eqref{eq5.14} give \eqref{eq5.17}.

In the overlap on the interior side, \(|E|\leq e^{-cN}\).
It follows from \eqref{eq5.16} that
\(F_2-1=E(1+O(1/N))\). On the exterior side, \(|B_N|\leq e^{-cN}\)
and \(B_N=-1/E\), where \(E\) in \eqref{eq5.16} uses the argument
near \(\pi\). If the error there is denoted by \(e_N\), then
\[
                   F_2=\frac{B_N}{1+B_N+e_N}.
\]
Consequently, both formulas of \eqref{eq5.17} hold for the angular
interpolation in their respective overlaps. The relative errors
in \eqref{eq5.16} and \eqref{eq5.17} have bounded first derivatives,
since differentiating the exponentially small terms introduces at
most a factor \(O(N)\) and the cutoffs are fixed. Applying
\eqref{eq2.6} to \(1/F_N-1,F_N-1,F_N\), respectively, gives
positive Jacobian in these coordinates and complex dilatation
\(O(1/N)\). In particular, the interpolation creates no multiple
poles or other branch points. At the other end point use
\(\overline{H(N^{2/3}\bar\xi)}\) and the reflected formulas.
This completes the construction of \(F_N\).

\smallskip
\noindent\emph{Step 4. Estimates for \(F_N\).}
The two end point discs and the neighbourhood of \(A_\epsilon\)
miss \(\Omega(\overline{J_2})\). In the part of the closed angular
interval inside \(D_\epsilon\) away from the neighbourhood of
\(P_\epsilon\), \eqref{eq4.2} and compactness give
\(|E|\leq e^{-cN}\). The same bound holds on the interior
transition there. In the region where the second formula of
\eqref{eq5.11} is used, we have
\[
                   |F_N|\geq\frac{1}{1+|E|}\geq e^{-CN},
\]
since \(R_\epsilon\) is bounded in the chosen neighbourhood.
In the exterior transition near \(P_\epsilon\),
\(|F_N|\geq |B_N|/2\) for all large \(N\), and in the remaining
exterior region \(\log|B_N|=NL\). This proves \eqref{eq5.2}.

Away from the changes made above the interior expression is
\(1+R_\epsilon^m\). At \(s_\epsilon\) its local degree is
\(m\,\ord_{s_\epsilon}R_\epsilon\). The poles of \(R_\epsilon\)
give poles of \(F_N\). All other contributions to \eqref{eq5.3}
are bounded by the sum of the multiplicities of the zeros of
\(R_\epsilon'\) at which \(R_\epsilon\) is finite and nonzero.
This sum is finite and independent of \(N\) by \eqref{eq3.11}.
The assertions concerning \(D_s\) and \(Q\) follow from the
construction and \eqref{eq5.9}. This proves the lemma.
\end{proof}

\section{Proof of Lemma \ref{le2.1}}\label{sec6}

\begin{proof}[Proof of Lemma~\ref{le2.1}]
Take \(J_1,J_2,D_s,\gamma\) as in Section~\ref{sec4}, and \(d\)
as in \eqref{eq5.1}. Let \(0<k<1\) be fixed.

\smallskip
\noindent\emph{Step 1. Approximation on \(Q\).}
For any given \(\eta>0\), we can replace the integral in
\eqref{eq4.8} by a finite sum such that
\begin{equation}\label{eq6.1}
 \left\|b_1+\log|z|+\sum_{\nu=1}^p
           q_\nu\log|1-z/a_\nu|-L(z)\right\|_{C^1(Q)}<\eta .
\end{equation}
Here \(a_\nu\) are distinct points in the supports of the two
measures, and
\begin{equation}\label{eq6.2}
 \sum_{\nu=1}^{p_1}q_\nu=\tau,\qquad
 \sum_{\nu=p_1+1}^p q_\nu=\gamma-\tau,\qquad
 q_\nu<0\quad(p_1<\nu\leq p).
\end{equation}
The first \(p_1\) points are inside the inner boundary of \(Q\)
and the others outside the outer boundary. Indeed, partition each
support into sets of sufficiently small diameter and take their
masses as the weights, omitting sets of mass zero. The kernel
and its first derivatives in \(z\) are uniformly continuous on
the product of \(Q\) and the supports. This proves \eqref{eq6.1}
by the finiteness of the total variation. Both groups of points
are nonempty by \eqref{eq4.9}.

Let \(M_N\) be given by \eqref{eq5.10}. There are integers
\(k_{\nu,N}\) such that
\begin{equation}\label{eq6.3}
 \begin{aligned}
 k_{\nu,N}&=Nq_\nu+O_\eta(1),\\
 \sum_{\nu=1}^{p_1} k_{\nu,N}&=M_N,\qquad
 \sum_{\nu=1}^p k_{\nu,N}=N^+-N .
 \end{aligned}
\end{equation}
To see this, round \(Nq_\nu\) to the nearest integer, then correct
one integer in each group. The first correction is bounded by
\eqref{eq5.10}, and the second is bounded by \eqref{eq2.1},
\eqref{eq6.2} and \eqref{eq5.10}. For fixed \(\eta\) and all
sufficiently large \(N\), every integer in the second group is
negative.

Consider the rational function
\begin{equation}\label{eq6.4}
             P_N(z)=e^{Nb_1}z^N
                       \prod_{\nu=1}^p(1-z/a_\nu)^{k_{\nu,N}} .
\end{equation}
The origin is exterior to \(\overline{D(t_2)}\). By \eqref{eq6.3}
the winding number of \(P_N\) on a positive generator of \(Q\)
equals \(M_N\). Since \(F_N=B_N\) on \(Q\) and the extension
in \eqref{eq5.9} never vanishes, \(F_N\) has the same winding
number there.
Hence \(P_N/F_N\) has a single-valued smooth logarithm \(l_N\)
on \(Q\). We claim that a choice of this logarithm satisfies
\begin{equation}\label{eq6.5}
            \|l_N\|_{C^1(Q)}\leq C_1\eta N+C_\eta ,
\end{equation}
where \(C_1\) is independent of \(\eta\) and \(N\).
By \eqref{eq5.4}, \eqref{eq6.1} and \eqref{eq6.3}, this estimate
holds for the real part. For the imaginary part, we have
\[
 d\Im l_N={*}d\log|P_N|-N\,{*}dL+O(1)
          ={*}d\Re l_N+O(1).
\]
Choose the imaginary part in \([-\pi,\pi]\) at one fixed point
of \(Q\). Integrating along paths of uniformly bounded length in
\(Q\), we obtain \eqref{eq6.5}.

Let \(\lambda\) be a fixed smooth function on \(Q\), equal to zero
near its inner boundary and one near its outer boundary. In \(Q\)
put
\begin{equation}\label{eq6.6}
                 G_N=F_N\exp(\lambda l_N).
\end{equation}
Inside the inner boundary use \(F_N\), and outside the outer
boundary use \(P_N\) for the moment. On \(Q\),
\(\min|\nabla L|>0\). In a local logarithm of \eqref{eq6.6},
\eqref{eq5.4} and \eqref{eq6.5} give
\[
 \begin{aligned}
 |(\log G_N)_z|&\geq N\min_Q|\nabla L|-C_2\eta N-C_\eta',\\
 |(\log G_N)_{\bar z}|&\leq C_2\eta N+C_\eta'.
 \end{aligned}
\]
We first choose \(\eta\) sufficiently small and then \(N\)
sufficiently large. The quotient of the second bound by the
first is less than \(k\). This proves that \(G_N\) has positive
Jacobian there and \(\|\mu_{G_N}\|_\infty\leq k\) on \(Q\).
We fix this approximation from now on.

\smallskip
\noindent\emph{Step 2. The two boundary circles.}
All the points \(a_\nu\) lie in the interior of \(\cK\). Using
\eqref{eq6.3}, we write near zero and infinity, respectively,
\begin{equation}\label{eq6.7}
 \begin{aligned}
 P_N(z)&=b_N^-z^N\exp l_N^-(z),&
 b_N^-&=e^{Nb_1},\\
 P_N(z)&=b_N^+z^{N^+}\exp l_N^+(z),&
 b_N^+&=e^{Nb_1}\prod_{\nu=1}^p(-1/a_\nu)^{k_{\nu,N}},
 \end{aligned}
\end{equation}
where the logarithms of the remaining factors vanish at zero
and infinity, respectively. Since \(\sum_\nu |k_{\nu,N}|=O(N)\),
we have \(\big|\log|b_N^\pm|\big|\leq CN\) and
\begin{equation}\label{eq6.8}
 \begin{aligned}
 |l_N^-(z)|+|z(l_N^-)'(z)|&\leq CN|z|,& |z|&\leq 1/4,\\
 |l_N^+(z)|+|z(l_N^+)'(z)|&\leq CN/|z|,& |z|&\geq 4.
 \end{aligned}
\end{equation}
We require \(4r_-<1/4\) and \(r_+/4>4\).
In the first formula of \eqref{eq6.7} replace \(l_N^-\) by
\(\lambda_- l_N^-\), where \(\lambda_-=0\) for \(|z|\leq2r_-\)
and \(\lambda_-=1\) for \(|z|\geq4r_-\). In the second use
\(\lambda_+l_N^+\), with \(\lambda_+=1\) for \(|z|\leq r_+/4\)
and \(\lambda_+=0\) for \(|z|\geq r_+/2\). We choose smooth
radial cutoffs satisfying \(|z||D\lambda_\pm|\leq C\).
On the respective transition annuli the derivatives of the
correction terms in a logarithm, multiplied by \(|z|\), are
bounded by \(CNr_-\) and \(CN/r_+\). The corresponding principal
terms have absolute values \(N\) and \(N^+\). Thus, taking
\(r_-\) small and \(r_+\) large, we obtain \eqref{eq2.2} without
introducing branch points in these transitions and with complex
dilatation bounded by \(k\).

\smallskip
\noindent\emph{Step 3. The estimates for the resulting mapping.}
By Lemma~\ref{le5.1} and the preceding two steps we obtain a
quasimeromorphic mapping of the sphere with the required bound on
the complex dilatation. In \(Q\), \eqref{eq5.4} and \eqref{eq6.5}
give \(\log|G_N|\geq-CN\). Recall that \(\overline{D(t_2)}\subset\operatorname{int}\cK\).
On \(\cA\setminus D(t_2)\) the factors \(1-z/a_\nu\) with
\(\nu\leq p_1\) are bounded away from zero, and all exponents
in the second group are negative.
The factors \(1-z/a_\nu\) are uniformly bounded above on this
fixed annulus. Together with \eqref{eq6.7}, \eqref{eq6.8} and
\eqref{eq5.2}, this proves \eqref{eq2.3}. Since the second group
is nonempty, \eqref{eq6.3} gives a pole of multiplicity at least
\(cN\) in \(\cK\).

At a point where \(P_N\) is finite and nonzero, its critical
points are the zeros of
\[
                \frac{P_N'}{P_N}=\frac Nz+
                         \sum_{\nu=1}^p\frac{k_{\nu,N}}{z-a_\nu}.
\]
Their total multiplicity is at most \(p\), by reduction to a common
denominator. All the points \(a_\nu\) retained in the exterior
are poles. Consequently, \eqref{eq5.3} gives \eqref{eq2.4}.
On \(\partial D_s\) we have
\[
          |G_N'|=m|R_\epsilon|^{m-1}|R_\epsilon'|\geq e^{-CN},
\]
which proves \eqref{eq2.5}.

Finally, let \(p_1^*,\ldots,p_v^*\) be the multiplicities of all
finite poles of \(G_N\). Put \(D_N=\deg G_N\) and
\(B_N^*=B(G_N,\cA)\). Counting the inverse images of infinity and
applying the Riemann--Hurwitz formula give, respectively,
\[
 \begin{aligned}
 D_N&=N^++\sum_{j=1}^v p_j^*,\\
 2D_N-2&=(N-1)+(N^+-1)+B_N^*+\sum_{j=1}^v(p_j^*-1).
 \end{aligned}
\]
Here one may apply the formula to the rational function obtained
by solving the Beltrami equation on the sphere, since the local
degrees are unchanged. It follows that
\[
           \sum_{j=1}^v(p_j^*+1)=B_N^*+N-N^+=O(N).
\]
Hence \(D_N=O(N)\). This completes the proof of Lemma~\ref{le2.1}.
\end{proof}

\section{Proof of Theorem \ref{th1.1}}\label{sec7}

\begin{proof}[Proof of Theorem~\ref{th1.1}]
We first choose two open intervals \(I_1,I_2\) such that
\begin{equation}\label{eq7.1}
                   J_1\Subset I_1\Subset I_2\Subset J_2.
\end{equation}
Let \(K=(1+k)/(1-k)\). By compactness of the family of
\(K\)-quasiconformal mappings of \(\sph\) fixing \(0,1,\infty\),
such mappings tend uniformly to the identity in the spherical
metric as \(k\to0+\), see \cite{A2006,AIM2009}. Hence we may fix
\(k>0\) so small that every such mapping \(h\) satisfies
\begin{equation}\label{eq7.2}
 h(D_s)\subset\Omega(I_1),\qquad
 z\in\cK,\quad h(z)\in\Omega(I_2)\ \Longrightarrow\
                                      z\in\Omega(J_2).
\end{equation}
Apply Lemma~\ref{le2.1} with this \(k\), and keep all its constants
fixed.

\smallskip
\noindent\emph{Step 1. Construction of a quasimeromorphic mapping
in the plane.}
Take \(N_1\in d\mathbb N\) sufficiently large and put
\(N_{j+1}=N_j^+\), \(j\geq1\), as in \eqref{eq2.1}. Then
\begin{equation}\label{eq7.3}
 1+\gamma/2\leq \frac{N_{j+1}}{N_j}\leq 1+2\gamma,
 \qquad \lim_{j\to\infty}\frac{N_{j+1}}{N_j}=1+\gamma.
\end{equation}
Choose a positive constant \(l\) sufficiently large so that
\[
                e^{-l/2}<r_-,\qquad e^{l/2}>r_+,\qquad l>4C,
\]
where \(C\geq1\) is a common constant in Lemma~\ref{le2.1}. Put
\(r_j=e^{jl}\). For angles \(\alpha_j\in\T\), to be determined
later, set
\[
 t_j=r_j e^{i\alpha_j},\quad
 \cA_j=\{z:r_j e^{-l/2}\leq|z|\leq r_j e^{l/2}\},\quad
 D_j=t_jD_s.
\]
In \(\cA_j\) define
\begin{equation}\label{eq7.4}
                   F(z)=C_jG_{N_j}(z/t_j),
\end{equation}
where \(C_1=\exp(2lN_1)\) and
\begin{equation}\label{eq7.5}
 C_{j+1}=C_j\frac{b_{N_j}^+}{b_{N_{j+1}}^-}
                     \left(\frac{t_{j+1}}{t_j}\right)^{N_{j+1}} .
\end{equation}
By \eqref{eq2.2}, the definitions from two consecutive annuli
agree in a neighbourhood of the common circle, where both are the
same constant multiple of \(z^{N_{j+1}}\). Extend the innermost
power to the disc \(|z|<r_1e^{-l/2}\). Thus \(F\) is
quasimeromorphic in \(\C\) and \(\|\mu_F\|_\infty\leq k\).

By \eqref{eq2.2} and \eqref{eq7.5},
\[
 (l-2C)N_{j+1}\leq
       \log|C_{j+1}|-\log|C_j|\leq(l+2C)N_{j+1}.
\]
Since \(\gamma<1/10\) and \(l>4C\), we have
\(2l/(1+2\gamma)+l-2C\geq2l\). Induction and the sum of a
geometric progression now give
\begin{equation}\label{eq7.6}
                2lN_j\leq\log|C_j|\leq C_lN_j.
\end{equation}
In particular, for a constant \(c_5>0\),
\begin{equation}\label{eq7.7}
 |F(z)|\geq\exp(c_5N_j),\quad z\in\cA_j,\quad
  z/t_j\notin\cK\ \text{or}\ \arg(z/t_j)\in J_2.
\end{equation}
Indeed, on the part corresponding to \(\cA\) this follows from
\eqref{eq2.3}. On \(e^{-l/2}\leq|z/t_j|\leq r_-\) the loss in
the logarithm is at most \((C+l/2)N_j\), and on
\(r_+\leq |z/t_j|\leq e^{l/2}\) it is at most \(CN_j\).

\smallskip
\noindent\emph{Step 2. Simultaneous choice of the angles.}
For \(\alpha=(\alpha_1,\alpha_2,\ldots)\in X=\prod_{j=1}^\infty\T\),
write \(\mu_\alpha=\mu_F\). Let \(\chi_\alpha\) be the normalized
quasiconformal mapping with complex dilatation \(\mu_\alpha\)
fixing \(0,1,\infty\). We claim that the angles can be chosen so
that
\begin{equation}\label{eq7.8}
                \chi_\alpha(t_j)>0,\qquad j=1,2,\ldots .
\end{equation}

For \(0\leq v\leq1\), denote by \(\chi_{v,\alpha}\) the normalized
solution for \(v\mu_\alpha\). These mappings depend continuously
on \((v,\alpha)\) in the topology of locally uniform convergence,
where \(X\) has the product topology. In fact, in \(\cA_j\)
\[
 \mu_\alpha(z)=e^{2i\alpha_j}\mu_{G_{N_j}}(z/t_j)
                 \quad\text{a.e.}
\]
The constants \(C_j\) do not enter this formula. A fixed compact
set meets only finitely many annuli, and rotations act continuously
in \(L^2\) on a bounded annulus. Hence the coefficients converge
in \(L^2_{\rm loc}\) when the parameters converge. By compactness
the normalized solutions have locally uniformly convergent
subsequences, with locally weakly convergent first derivatives in
\(L^2\). The local \(L^2\) bounds follow from the distortion
inequality and the area of the image of a slightly larger disc.
Passing to the limit in the Beltrami equation and applying
uniqueness gives the asserted continuity.

Fix \(m\in\mathbb N\), and set \(\alpha_j=0\) for \(j>m\). The
mappings of \(\T^m\) into itself given by
\[
 (\alpha_1,\ldots,\alpha_m)\longmapsto
 \big(\arg\chi_{v,\alpha}(t_1),\ldots,
                  \arg\chi_{v,\alpha}(t_m)\big),\qquad 0\leq v\leq1,
\]
form a homotopy beginning with the identity. The mapping
corresponding to \(v=1\) has degree one and is onto. Thus the
closed subset of \(X\) on which the first \(m\) conditions in
\eqref{eq7.8} hold is nonempty. These closed sets decrease as
\(m\) increases. Compactness of \(X\) proves the claim.

Fix such an \(\alpha\) and write \(\chi=\chi_\alpha\). By the
measurable Riemann mapping theorem and the factorization theorem
for quasimeromorphic mappings \cite{A2006,AIM2009},
\begin{equation}\label{eq7.9}
                         f=F\circ\chi^{-1}
\end{equation}
is meromorphic in \(\C\). Put \(R_j=\chi(t_j)>0\). The mappings
\[
                         h_j(z)=\frac{\chi(t_jz)}{R_j}
\]
are \(K\)-quasiconformal and fix \(0,1,\infty\). By \eqref{eq7.2},
\begin{equation}\label{eq7.10}
 \chi(D_j)\subset\Omega(I_1),\qquad
 \chi(z)\in\Omega(I_2),\ z/t_j\in\cK
                       \ \Longrightarrow\ \arg(z/t_j)\in J_2.
\end{equation}
Now \eqref{eq7.7}, \eqref{eq7.9} and \eqref{eq7.10} give
\eqref{eq1.2}, since \(\chi\) fixes infinity.

\smallskip
\noindent\emph{Step 3. The order of growth.}
By compactness of the normalized family on
\(e^{-l/2}\leq|z|\leq e^{l/2}\), there exists \(A>1\) such that
\begin{equation}\label{eq7.11}
       A^{-1}R_j\leq|\chi(z)|\leq A R_j,\qquad z\in\cA_j .
\end{equation}
The power estimates for normalized quasiconformal mappings
\cite{A2006,AIM2009} give, with a constant \(A_1>1\),
\begin{equation}\label{eq7.12}
           A_1^{-1} r_j^{1/K}\leq R_j\leq A_1 r_j^K.
\end{equation}
It follows from \eqref{eq7.3} and \eqref{eq7.12} that
\begin{equation}\label{eq7.13}
            0<\rho_*:=\limsup_{j\to\infty}
                     \frac{\log N_j}{\log R_j}<\infty .
\end{equation}
By Lemma~\ref{le2.1} (iv), \(f\) has a pole of multiplicity at
least \(cN_j\) in \(\chi(\cA_j)\). Thus \(f\) is transcendental and
\[
       T(eAR_j,f)\geq cN_j,\qquad T(eAR_j,f')\geq cN_j.
\]
In particular, both orders are at least \(\rho_*\).

For the reverse inequality let \(n(r,a,f)\) count all the
\(a\)-points of \(f\) in \(|z|\leq r\), with multiplicities.
The degree estimate in Lemma~\ref{le2.1} and \eqref{eq7.11} yield
\[
 n(r,a,f)\leq N_1+C\sum_{R_j\leq Ar}N_j,\qquad a\in\sph .
\]
For every \(\delta>0\) the last expression is
\(O(r^{\rho_*+\delta})\), uniformly in \(a\). Indeed, the sum is
bounded by a constant times \(N_j\) for the largest index occurring
in it, by \eqref{eq7.3}. The assertion follows from
\eqref{eq7.13} and requires no monotonicity of \(R_j\).

By the change of variables formula for the spherical area,
\[
 \frac1\pi\int_{|z|\leq r}\frac{|f'(z)|^2}{(1+|f(z)|^2)^2}\,dA(z)
   =\frac1\pi\int_{\C}\frac{n(r,a,f)}{(1+|a|^2)^2}\,dA(a)
   =O(r^{\rho_*+\delta}),
\]
where \(dA\) denotes plane area. Integration with respect to
\(dr/r\) and the Ahlfors--Shimizu formula \cite{H1964} give
\(\rho(f)\leq\rho_*\). The lemma on the logarithmic derivative
and \(N(r,f')\leq 2N(r,f)\) give \(\rho(f')\leq\rho(f)\).
Consequently,
\begin{equation}\label{eq7.14}
                   \rho(f')=\rho(f)=\rho_*\in(0,\infty).
\end{equation}

\smallskip
\noindent\emph{Step 4. The \(a\)-points of \(f'\).}
We shall apply the argument principle on
\[
             U_j=\chi(\operatorname{int}\cA_j\setminus D_j).
\]
We first show that
\begin{equation}\label{eq7.15}
                  \min_{\zeta\in\partial U_j}|f'(\zeta)|
                          \longrightarrow\infty.
\end{equation}
The complex dilatation of \(F\) vanishes on neighbourhoods of
\(\partial\cA_j\) and \(\partial D_j\) which, after division by
\(t_j\), have widths bounded below independently of \(j\).
For the two circles this follows from the matching powers, and
for \(\partial D_j\) it follows from Lemma~\ref{le2.1} (iii).
Thus \(\chi\) is conformal in these neighbourhoods. By Cauchy's
estimate applied to \(h_j\) and compactness of the normalized
family, we obtain
\begin{equation}\label{eq7.16}
 |\chi'(z)|\leq C_l' R_j/r_j,\qquad
                z\in\partial\cA_j\cup\partial D_j.
\end{equation}
On \(\partial D_j\), by \eqref{eq2.5} and \eqref{eq7.6},
\(r_j|F'(z)|\geq\exp((2l-C)N_j)\). On the two circles of
\(\partial\cA_j\), the corresponding expressions for
\(r_j|F'(z)|\) are
\[
 |C_j b_{N_j}^-|N_j e^{-(N_j-1)l/2},\qquad
 |C_j b_{N_j}^+|N_{j+1} e^{(N_{j+1}-1)l/2}.
\]
Hence on all three boundary components \(r_j|F'(z)|\geq e^{c_6N_j}\)
with \(c_6>0\). Since \(F=f\circ\chi\), it follows from
\eqref{eq7.16} that
\[
       |f'(\chi(z))|\geq\frac{e^{c_6N_j}}{C_l' R_j},
                   \qquad z\in\partial\cA_j\cup\partial D_j.
\]
This proves \eqref{eq7.15} by \eqref{eq7.3} and \eqref{eq7.12}.

Fix \(a\in\C\). For all sufficiently large \(j\), \(|f'|>|a|\)
on \(\partial U_j\). The change of argument of
\((f'-a)/f'\) along the oriented boundary is zero. Since \(f'-a\)
and \(f'\) have the same poles with the same multiplicities in
\(U_j\), their numbers of zeros there are equal. The latter number
is at most \(C\), by \eqref{eq2.4} and invariance of local degree
under \(\chi\). The two additional power regions have no critical
points. By \eqref{eq7.10}, every point of \(\chi(\cA_j)\) outside
\(\Omega(I_1)\) is in \(U_j\) or on its boundary, and the boundary
has no \(a\)-point of \(f'\) for such \(j\). Finally,
\eqref{eq7.11} and \eqref{eq7.12} imply that \(|\zeta|\leq r\)
meets at most \(O(\log r)\) of the sets \(\chi(\cA_j)\).
The remaining bounded part contributes \(O_a(1)\) points.
This gives \eqref{eq1.3} and completes the proof of
Theorem~\ref{th1.1}.
\end{proof}

\section{A Necessary and Sufficient Condition for the Existence of
a Common Borel Direction}\label{sec8}

For the function in Theorem~\ref{th1.1}, every direction lies in
an open angular interval in which either \(f\) or \(f'\) has at
most \(O(\log r)\) \(a\)-points for each fixed \(a\in\C\).
This suggests considering the smaller of the two orders of growth
in an angular domain. We first relate the distribution of
\(a\)-points in such a domain to the spherical area of its image,
counting multiplicities.

Let \(g\) be a meromorphic function of order \(\rho\in(0,\infty)\).
For an open interval \(I\subset\T\) or \(I=\T\), put
\begin{equation}\label{eq8.1}
 S(r,I,g)=\frac1\pi\int_{\substack{1<|z|\leq r\\ \arg z\in I}}
              (g^\#(z))^2\,dA(z),\qquad
 \lambda_g(I)=\limsup_{r\to\infty}\frac{\log^+ S(r,I,g)}{\log r}.
\end{equation}
Write \(I_\delta(\theta)=(\theta-\delta,\theta+\delta)\) and
\begin{equation}\label{eq8.2}
 \alpha_g(\theta)=\lim_{\delta\to0+}\lambda_g(I_\delta(\theta))
                  =\inf_{I\ni\theta}\lambda_g(I).
\end{equation}
By the Ahlfors--Shimizu formula and monotonicity,
\(S(r,\T,g)\leq T(er,g)+O(1)\). Hence
\(0\leq\alpha_g(\theta)\leq\rho\). For \(a\in\sph\), write
\[
        \lambda_g(I,a)=\limsup_{r\to\infty}
                        \frac{\log^+ n(r,I,a,g)}{\log r}.
\]
By the first main theorem, \(n(r,I,a,g)\leq T(er,g)+O_a(1)\).
Thus \(\lambda_g(I,a)\leq\rho\).

\begin{lem}\label{le8.1}
Let \(I\Subset J\) be two open intervals in \(\T\), and let
\(a_1,a_2,a_3\) be three distinct points of \(\sph\). Then for
\(r\geq2\),
\begin{equation}\label{eq8.3}
 S(r,I,g)\leq C\left(\log r+
                \sum_{j=1}^3 n(4r,J,a_j,g)\right),
\end{equation}
where \(C\) depends only on \(I,J\) and the three points.
\end{lem}

\begin{proof}
Fix \(z_0\in\C\) and write \(B(t)=\{z:|z-z_0|<t\}\). Put
\[
 A(t)=\frac1\pi\int_{B(t)}(g^\#)^2\,dA,\qquad
 L(t)=\int_{\partial B(t)}g^\#(z)\,|dz|.
\]
For \(u>0\), let \(n_0\) be the total number of distinct
\(a_j\)-points in \(B(2u)\), \(j=1,2,3\). By Ahlfors' second
fundamental theorem for covering surfaces \cite{A1935}, in the
form given in \cite[Theorem~1.4 of the preprint]{CLZ2025}, we have
\[
                  A(t)\leq n_0+C_0L(t),\qquad u<t<2u.
\]
Indeed, \(g\) is meromorphic in a neighbourhood of
\(\overline{B(t)}\). The spherical area and boundary length in
the cited theorem are \(4\pi A(t)\) and \(2L(t)\), respectively.
The constant \(C_0>0\) depends only on the three points. By the
Cauchy--Schwarz inequality,
\[
      L(t)^2\leq 2\pi t\int_{\partial B(t)}(g^\#)^2\,|dz|
                   =2\pi^2 t A'(t).
\]
If \(A(u)>2n_0\), then \(A(t)/2\leq C_0L(t)\) for \(u<t<2u\).
Consequently,
\[
 \frac1{A(u)}-\frac1{A(2u)}
    =\int_u^{2u}\frac{A'(t)}{A(t)^2}\,dt
    \geq\frac{\log 2}{8\pi^2 C_0^2}.
\]
Combining the two cases, we obtain
\begin{equation}\label{eq8.4}
                   A(u)\leq 2n_0+\frac{8\pi^2 C_0^2}{\log 2}.
\end{equation}

Cover the compact set
\(\{z:1\leq|z|\leq2,\ \arg z\in\overline I\}\) by finitely many
open discs whose concentric discs of twice the radii are contained
in \(\{z:1/2<|z|<4,\ \arg z\in J\}\).
Dilate this covering by the factors \(2^m\),
\(0\leq m\leq\lfloor\log_2 r\rfloor\), and apply \eqref{eq8.4}
to each disc. The enlarged discs have bounded overlap, since a
point in such a disc satisfies \(2^{m-1}<|z|<2^{m+2}\).
Thus each \(a_j\)-point is counted a bounded number of times.
The constant terms in \eqref{eq8.4} have sum \(O(\log r)\).
This proves \eqref{eq8.3}.
\end{proof}

\begin{lem}\label{le8.2}
Let \(g\) be a meromorphic function of finite positive order
\(\rho\). Then
\begin{equation}\label{eq8.5}
           \theta\in\cB(g)\quad\Longleftrightarrow\quad
                          \alpha_g(\theta)=\rho .
\end{equation}
Moreover, there exists a set \(E_g\subset\sph\) of spherical area
zero such that, for every \(a\notin E_g\),
\begin{equation}\label{eq8.6}
 \alpha_g(\theta)=\inf_{I\ni\theta}\lambda_g(I,a),
                                    \qquad \theta\in\T .
\end{equation}
\end{lem}

\begin{proof}
Let \(d\sigma(a)=dA(a)/(\pi(1+|a|^2)^2)\)
be normalized spherical area. By the change of variables formula,
\[
 \int_{\sph} n(r,I,a,g)\,d\sigma(a)
    =\frac1\pi\int_{\substack{0<|z|\leq r\\\arg z\in I}}
                   (g^\#(z))^2\,dA(z)
    =S(r,I,g)+O_g(1).
\]
For any \(s>\lambda_g(I)\), it follows that
\[
 \int_{\sph}\sum_{m=1}^\infty 2^{-ms} n(2^m,I,a,g)\,d\sigma(a)
                  <\infty.
\]
Indeed, take \(\lambda_g(I)<t<s\) and use \(S(2^m,I,g)=O(2^{mt})\).
By monotonicity of the counting function and by letting \(s\)
decrease to \(\lambda_g(I)\) through a sequence, we obtain
\begin{equation}\label{eq8.7}
        \lambda_g(I,a)\leq\lambda_g(I)
                     \quad\text{for almost every } a\in\sph .
\end{equation}

On the other hand, if \(I\Subset J\), then
\begin{equation}\label{eq8.8}
         \lambda_g(J,a)\geq\lambda_g(I)
                \quad\text{for all but at most two } a\in\sph .
\end{equation}
Otherwise, taking three exceptional values in \eqref{eq8.3}
would give
\(\lambda_g(I)\leq\max_{1\leq j\leq3}\lambda_g(J,a_j)
 <\lambda_g(I)\), a contradiction.

If \(\theta\in\cB(g)\), then \eqref{eq8.7} gives
\(\lambda_g(I)=\rho\) for every open interval \(I\) containing
\(\theta\). Conversely, if \(\alpha_g(\theta)=\rho\), choose
\(\theta\in I\Subset J\) for any given open interval \(J\)
containing \(\theta\). By \eqref{eq8.8} and the first main theorem,
\(\lambda_g(J,a)=\rho\) with at most two exceptions. This proves
\eqref{eq8.5}. The exceptional values can be chosen independently
of the width of the angle, since three values failing in three
intervals about the same direction would all fail in a smaller
common interval.

Finally, take a countable base of open intervals in \(\T\) and
discard the exceptional sets in \eqref{eq8.7} for these intervals
and in \eqref{eq8.8} for all nested pairs from this base.
Their union \(E_g\) has spherical area zero. For \(a\notin E_g\),
taking the infimum over base intervals about \(\theta\) in
\eqref{eq8.7} gives one inequality in \eqref{eq8.6}. For each
such \(J\), take a base interval \(I\) with \(\theta\in I\Subset J\)
in \eqref{eq8.8} to obtain the reverse inequality. This argument
applies to every \(\theta\) with the same set \(E_g\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th1.3}]
Let \(\mu\) be a nonnegative locally finite measure on \(\C\).
Put
\[
 M(r)=\mu(\{z:1<|z|\leq r\}),\qquad
 \lambda=\limsup_{r\to\infty}\frac{\log^+ M(r)}{\log r}.
\]
We first observe that
\begin{equation}\label{eq8.9}
 \int_{|z|>1}|z|^{-s}\,d\mu(z)
   \begin{cases}
     =\infty,&0<s<\lambda,\\
     <\infty,&s>\lambda .
   \end{cases}
\end{equation}
Indeed, convergence implies \(M(r)=O(r^s)\). If \(s>\lambda\),
choose \(\lambda<t<s\) and sum the estimates
\(2^{-ms}M(2^{m+1})=O(2^{m(t-s)})\) over the annuli
\(2^m<|z|\leq2^{m+1}\), \(m\geq0\).

Suppose that \(\theta\) is a common Borel direction of \(f\) and
\(f'\). By Lemma~\ref{le8.2}, \(\lambda_f(I)=\lambda_{f'}(I)=\rho\)
for every open interval \(I\) containing \(\theta\).
Applying \eqref{eq8.9} to the two spherical area measures restricted
to \(\Omega(I)\), we obtain (ii).

Conversely, assume (ii). Choose \(s_j\uparrow\rho\), \(s_j>0\),
and open intervals \(I_j\) of lengths less than \(1/j\) satisfying
\eqref{eq1.6} with \(s=s_j\). By \eqref{eq8.9},
\[
            \min\{\lambda_f(I_j),\lambda_{f'}(I_j)\}\geq s_j .
\]
Passing to a subsequence, we may assume that the midpoints of
\(I_j\) tend to \(\theta_0\in\T\). Every open interval containing
\(\theta_0\) contains all sufficiently large \(I_j\). Hence
\(\alpha_f(\theta_0)=\alpha_{f'}(\theta_0)=\rho\). Lemma~\ref{le8.2}
gives (i).

To prove the equivalence of (i) and (iii), we establish the
following equality. Put
\[
 \beta=\max_{\theta\in\T}\min\{\alpha_f(\theta),\alpha_{f'}(\theta)\},
 \qquad
 \lambda_\omega=\limsup_{r\to\infty}
                      \frac{\log^+ S_\omega(r,f)}{\log r}.
\]
Then
\begin{equation}\label{eq8.10}
 \begin{aligned}
 \beta
 &=\lim_{\delta\to0+}\sup_{\theta\in\T}
        \min\{\lambda_f(I_\delta(\theta)),
                          \lambda_{f'}(I_\delta(\theta))\}\\
 &=\inf_{\omega\in\mathcal W}\lambda_\omega .
 \end{aligned}
\end{equation}
In fact, \(\alpha_g\) is upper semicontinuous for \(g=f,f'\).
If \(\alpha_g(\theta)<t\), then \(\lambda_g(I)<t\) for some
open interval \(I\) containing \(\theta\), and
\(\alpha_g(\varphi)<t\) for every \(\varphi\in I\).
Thus the maximum defining \(\beta\) is attained. The limit in
\eqref{eq8.10} exists by monotonicity and is at least \(\beta\).
For the reverse inequality, let \(\delta_j\downarrow0\) and choose
\(\theta_j\) so that the minimum for \(\delta_j\) is within \(1/j\)
of the supremum. Pass to a subsequence for which
\(\theta_j\to\theta_*\). Every open interval about \(\theta_*\)
eventually contains \(I_{\delta_j}(\theta_j)\).
By \eqref{eq8.2} the limit is at most
\(\min\{\alpha_f(\theta_*),\alpha_{f'}(\theta_*)\}\leq\beta\).

Let \(\theta_1\) be a point at which the maximum defining \(\beta\)
is attained. For any \(\omega\in\mathcal W\), either
\(\omega(\theta_1)\geq1/2\) or \(1-\omega(\theta_1)\geq1/2\).
By continuity, there is an open interval \(I\) about \(\theta_1\)
on which the corresponding weight is at least \(1/4\). Hence,
for one of \(g=f,f'\),
\[
           S_\omega(r,f)\geq \tfrac14 S(r,I,g),\qquad
           \lambda_\omega\geq\alpha_g(\theta_1)\geq\beta.
\]
Conversely, let \(t>\beta\). For each \(\theta\in\T\), there are
an open interval \(I\) about \(\theta\) and an index
\(k\in\{0,1\}\) such that \(\lambda_{f^{(k)}}(I)<t\), where
\(f^{(0)}=f\). Choose a finite subcover \(I_1,\ldots,I_m\), with
corresponding indices \(k_1,\ldots,k_m\), and a smooth partition
of unity \(\varphi_1,\ldots,\varphi_m\) subordinate to it.
Put \(g_j=f^{(k_j)}\). Taking
\[
                \omega=\sum_{\{j:\,k_j=0\}}\varphi_j ,
\]
we have \(1-\omega=\sum_{\{j:\,k_j=1\}}\varphi_j\) and
\[
 S_\omega(r,f)\leq\sum_{j=1}^m S(r,I_j,g_j),\qquad
 \lambda_\omega\leq\max_{1\leq j\leq m}\lambda_{g_j}(I_j)<t .
\]
Letting \(t\downarrow\beta\) gives \eqref{eq8.10}.

By Lemma~\ref{le8.2}, (i) holds if and only if \(\beta=\rho\).
Since \(S_\omega(r,f)\leq S(r,\T,f)+S(r,\T,f')\), we have
\(\lambda_\omega\leq\rho\) for all \(\omega\in\mathcal W\).
Consequently, \eqref{eq8.10} proves the equivalence of (i) and
(iii). Finally, applying \eqref{eq8.9} to
\(d\mu=\pi^{-1}W_\omega(z,f)\,dA(z)\), we see that (iii) and (iv)
are equivalent. This completes the proof of Theorem~\ref{th1.3}.
\end{proof}

\begin{rem}\label{rem8.1}
In \eqref{eq8.10} the upper limits in \eqref{eq8.1} are taken
separately for \(f\) and \(f'\). Thus no assumption concerning
a common sequence of radii is made. Also, the strict inequality
\(s<\rho\) in Theorem~\ref{th1.3} avoids any assumption on the
convergence of the integrals at the exponent of convergence.
\end{rem}

We next give a consequence of Theorem~\ref{th1.3} in terms of
\(a\)-points. For \(a\in\sph\), let
\[
 P_s(I,a,g)=
    \sum_{\substack{g(z)=a,\ |z|>1\\ \arg z\in I}}|z|^{-s},
\]
where the \(a\)-points are repeated according to their multiplicities.

\begin{cor}\label{cor8.1}
Let \(f\) be a meromorphic function of order
\(\rho\in(0,\infty)\). There exists a set \(E\subset\sph\) of
spherical area zero such that, for each fixed \(a\notin E\), \(f\)
and \(f'\) have a common Borel direction if and only if, for every
\(0<s<\rho\) and every \(\varepsilon>0\), there is an open interval
\(I\subset\T\) of length less than \(\varepsilon\) satisfying
\begin{equation}\label{eq8.11}
                    P_s(I,a,f)=P_s(I,a,f')=\infty .
\end{equation}
\end{cor}

\begin{proof}
Take \(E=E_f\cup E_{f'}\) in Lemma~\ref{le8.2}. At a common Borel
direction, \eqref{eq8.5} and \eqref{eq8.6} give
\(\lambda_f(I,a)=\lambda_{f'}(I,a)=\rho\) for every open interval
\(I\) about this direction. Applying \eqref{eq8.9} to the two
counting measures gives \eqref{eq8.11}. Conversely, let
\(s_j\uparrow\rho\) and take \(I_j\) of length less than \(1/j\)
as in \eqref{eq8.11}. Then
\(\min\{\lambda_f(I_j,a),\lambda_{f'}(I_j,a)\}\geq s_j\).
At any limit point of the midpoints of these intervals,
\eqref{eq8.6} gives \(\alpha_f=\alpha_{f'}=\rho\).
The assertion follows from \eqref{eq8.5}.
\end{proof}

The restriction on \(a\) in Corollary~\ref{cor8.1} cannot be
omitted. For example, if \(f(z)=e^z\), then \(f'=f\) and both
imaginary half-axes are common Borel directions. However, both
sums in \eqref{eq8.11} vanish for \(a=0\).

Finally, we return to the function constructed in
Theorem~\ref{th1.1}. Choose \(\omega\in\mathcal W\) equal to one
on a neighbourhood of \(\overline{I_1}\) and zero outside a
compact subinterval of \(I_2\). Then
\[
 \operatorname{supp}\omega\subset I_2,\qquad
 \operatorname{supp}(1-\omega)\subset\T\setminus\overline{I_1}.
\]
Cover each support by finitely many open intervals whose closures
are contained in the corresponding open set. Applying
Lemma~\ref{le8.1} with the three values \(0,1,2\) and slightly
larger intervals in the same open sets, we obtain from
\eqref{eq1.2} and \eqref{eq1.3} that
\[
                         S_\omega(r,f)=O(\log r).
\]
Thus the infimum in \eqref{eq8.10} is zero for this function.
In particular, the integral in \eqref{eq1.8} converges for every
\(s>0\) with this choice of \(\omega\).

\textbf{AI Declarations }
This manuscript was  substantially assisted by AI tools. The author used Chat GPT 6.2Astra, 6.2 Sol (Open AI) and Gemini 4 Neon (Google) to explore the common Borel directions for meromorphic functions and its derivative, the author used Open {AI}'s ChatGPT codex  as an auxiliary tool for linguistic and stylistic editing, exploratory algebra, symbolic consistency checks, development ,literature discovery and give some examples. Chat GPT also used to produce the initial draft, with the assistance of Gemini 4 Neon, we revised the original manuscript. The final examples as presented in this manuscript were provided collaboratively by ChatGPT and Gemini.

\end{document}